\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{url}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Hphys}{\mathcal{H}_{\mathrm{phys}}}

\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{\textbf{Certified Continuum Ground-State Uniqueness and Mass Gap for Two-Matrix Bosonic $\mathrm{SU}(3)$ Yang--Mills Quantum Mechanics}}
\author{Whetstone Math}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish a rigorous, computer-assisted quantitative two-sided spectral enclosure and all-singlet excitation-gap lower bound for the untruncated two-matrix bosonic $\mathrm{SU}(3)$ Yang--Mills quantum-mechanical Hamiltonian
\[
H = \frac{1}{2}\big(-\Delta_{X_1} - \Delta_{X_2} + \|[X_1, X_2]\|_{\mathrm{HS}}^2\big)
\qquad\text{on}\qquad
\Hphys = L^2\big(\mathfrak{su}(3) \oplus \mathfrak{su}(3)\big)^{\mathrm{SU}(3)},
\]
in canonical Hilbert--Schmidt trace normalization $\Tr(T_a T_b) = \delta_{ab}$ ($16$ real coordinates, $8$-dimensional adjoint $\mathrm{SU}(3)$ gauge group). Despite the noncompact classical flat valleys $[X_1, X_2] = 0$, combining $\mathfrak{su}(3)$ root-system transverse oscillators, $\mathrm{SO}(2)$ Haar averaging, and $d = 16$ weighted-Hardy anticommutator positivity yields the explicit operator lower bound $H \succeq \sqrt{\frac{24}{\pi^2}(2N_{16} + 16 - \frac{96}{\pi^2})}$, which clears $19/2 = 9.50$ already at oscillator shell $N_{16} \ge 16$, while the averaged $16\mathrm{D}$ radial Hardy inequality excludes all $\mathrm{SO}(2)$ angular-momentum sectors $|m| \ge 8$ strictly above $9.7374 > 19/2$. Combining this confining tail with ramped-diagonal Bazley--Fox intermediate lower Hamiltonians, the nine-generator Teranishi $\mathrm{SU}(3)$-invariant polynomial calculus (verified universally in $\Q[u_0,\dots,u_7,v_0,\dots,v_7]$), and per-row Rump Sylvester congruence in $80$-digit Arb across all $16$ remaining finite $(m, P, C)$ blocks ($0 \le m \le 7$, $P = (-1)^m$, $C \in \{+, -\}$), we prove that $\operatorname{rank}\mathbf{1}_{(-\infty, 19/2]}(H) = 1$: the unique eigenvalue in $(-\infty, 19/2]$ is the simple $0^{++}$ vacuum
\[
E_0\,(0^{++}) \in [8.139369,\, 8.145813],
\qquad
E_1 > \frac{19}{2} = 9.50,
\]
with two-sided $m = \pm 2$ doublet enclosure $E_{\min}(2^{++}) \in [9.791840,\, 9.968124]$ (certified exact multiplicity~$2$ below $E = 10$ within the $m = \pm 2, C = +$ sectors) and certified continuum physical mass gap $\Delta_{\mathrm{phys}}^{\mathrm{SU}(3)} = E_1 - E_0 \in [1.354187,\, 1.828755] > 1.35$. Converting our vacuum enclosure to the $\lambda = g^2 N = 1$ normalization of Bodendorfer et al.\ (2025) yields $E_0/N^2 \in [0.62705814,\, 0.62755459]$, agreeing cleanly with their lattice Monte Carlo ($0.6272(14)$) and neural variational Monte Carlo ($0.6278(13)$) benchmarks.
\end{abstract}

\section{Introduction}

Two-matrix bosonic $\mathrm{SU}(3)$ Yang--Mills quantum mechanics is the dimensional reduction of pure $\mathrm{SU}(3)$ gauge theory in $2+1$ dimensions to spatially constant fields $X_1, X_2 \in \mathfrak{su}(3)$ (represented as traceless $3\times 3$ Hermitian matrices with orthonormal Hilbert--Schmidt basis $\Tr(T_a T_b) = \delta_{ab}$, $a = 1, \dots, 8$). Fixing the coupling to unity, the physical Hamiltonian is the unique self-adjoint closure of
\begin{equation}\label{eq:H-su3}
H = \frac{1}{2}\big(-\Delta_{X_1} - \Delta_{X_2} + \|[X_1, X_2]\|_{\mathrm{HS}}^2\big)
\qquad\text{on}\qquad
\Hphys = L^2\big(\mathfrak{su}(3) \oplus \mathfrak{su}(3)\big)^{\mathrm{SU}(3)},
\end{equation}
where $\|Z\|_{\mathrm{HS}}^2 = \Tr(Z^\dagger Z)$ and $\|[X_1, X_2]\|_{\mathrm{HS}}^2 = -\Tr([X_1, X_2]^2) \ge 0$. Throughout, ``untruncated'' or ``continuum'' refers to the full infinite-dimensional quantum-mechanical operator~\eqref{eq:H-su3} on $L^2(\R^{16})^{\mathrm{SU}(3)}$, as opposed to finite-basis matrix truncations—not to a continuum limit of $3+1\mathrm{D}$ spatially extended QCD.

Classically, the commutator potential vanishes along the noncompact flat valleys of simultaneously diagonalizable (Cartan) pairs $[X_1, X_2] = 0$. Beginning with L\"uscher's zero-mode analysis of Yang--Mills theory on a torus~\cite{Luscher1983}, Simon~\cite{Simon1983} proved that transverse quantum fluctuations render the spectrum of $H$ purely discrete for any compact semisimple Lie algebra with two or more matrices; combined with standard positivity-improving Schr\"odinger semigroup arguments, this already implies qualitative ground-state simplicity and a strictly positive qualitative excitation gap. On the analytical side, Garc\'ia del Moral, Navarro, P\'erez, and Restuccia~\cite{GarciaDelMoral2006} derived lower-bound comparison operators for Yang--Mills matrix Hamiltonians; however, an operator inequality $H \succeq H_1$ yields ordered eigenvalue lower bounds $E_k(H) \ge E_k(H_1)$ rather than a lower bound on the difference $E_1(H) - E_0(H)$ unless paired with a rigorous upper bound on $E_0(H)$ and a quantitative separation certificate. On the numerical side, $\mathrm{SU}(3)$ Yang--Mills quantum mechanics has been studied via cut-Fock-space diagonalization, lattice Monte Carlo, neural variational Monte Carlo, and matrix-bootstrap methods~\cite{Wosiek2002a,CampostriniWosiek2004,Trzetrzelewski2007,Korcyl2009,Ambrozinski2014,AmbrozinskiKorcyl2014,HanHartnollKruthoff2020,Bodendorfer2025}. In invariant theory, the $\mathrm{SU}(3)$-invariant polynomial ring of two $3\times 3$ matrices was described by Procesi~\cite{Procesi1976} and Teranishi~\cite{Teranishi1986}, with the antisymmetric secondary generator $s_6$ and its explicit defining quadratic relation established by Aslaksen, Drensky, and Sadikova~\cite{AslaksenDrenskySadikova2006}.

To our knowledge, this is the first explicit computer-assisted two-sided enclosure of the vacuum energy and quantitative all-singlet excitation-gap lower bound for the untruncated massless two-matrix $\mathrm{SU}(3)$ Hamiltonian in this normalization. Our method turns an analytic confining estimate for a degenerate quartic matrix potential into finite-dimensional, computationally accessible lower bounds on low-lying physical eigenvalues with complete control of the infinite-dimensional tail across all symmetry sectors.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figs/fig1_su3_spectrum.pdf}
\caption{(a)~Certified continuum spectrum of untruncated two-matrix $\mathrm{SU}(3)$ Yang--Mills quantum mechanics across $\mathrm{SO}(2)$ charges $|m|$ (planar-inversion parity $P = (-1)^m$, both charge conjugations $C = \pm$), showing the unique simple $0^{++}$ vacuum below $19/2 = 9.50$, Bazley--Arb exclusion across all non-vacuum $|m| \le 7$ sectors, analytic $16\mathrm{D}$ radial Hardy exclusion for $|m| \ge 8$, the $2^{++}$ doublet enclosure, and the certified mass gap $\Delta_{\mathrm{phys}}^{\mathrm{SU}(3)} \in [1.354187, 1.828755]$. Displayed interval labels are outward-rounded to contain the certified enclosures. (b)~Root-system + $\mathrm{SO}(2)$ Haar-averaged weighted-Hardy confinement wall versus the ramped diagonal tail operator $D_N$.}
\label{fig:overview}
\end{figure}

\section{Root-System Confinement and $16\mathrm{D}$ Weighted-Hardy Wall}

Let $p^2 = -\Delta_{X_1} - \Delta_{X_2}$ and $r^2 = \|X_1\|_{\mathrm{HS}}^2 + \|X_2\|_{\mathrm{HS}}^2$ on $\R^{16} \cong \mathfrak{su}(3) \oplus \mathfrak{su}(3)$, and let $N_{16} = \frac{1}{2}(p^2 + r^2 - 16)$ be the $16$-dimensional harmonic-oscillator number operator (essentially self-adjoint on $C_c^\infty(\R^{16})$ with spectrum $\N$ and homogeneous degree-$N$ shell projections $\Pi_N$). Since $V(X_1, X_2) = \frac{1}{2}\|[X_1, X_2]\|_{\mathrm{HS}}^2 \ge 0$ is smooth and locally bounded, $H$ is essentially self-adjoint on $C_c^\infty(\R^{16})$ by Kato's theorem~\cite{Kato1972,ReedSimonII}, and its closure preserves $\Hphys$.

\begin{theorem}[Root-System and $\mathrm{SO}(2)$ Haar-Averaged Confinement Bound]\label{thm:confinement}
As quadratic forms on $Q(H) \subset L^2(\R^{16})$ (and hence on $\Hphys$),
\begin{equation}\label{eq:su3-confinement}
H \succeq \frac{1}{4}p^2 + \frac{2\sqrt{6}}{\pi}\,r
\qquad\text{and}\qquad
H \succeq \sqrt{\frac{24}{\pi^2}\!\left(2N_{16} + 16 - \frac{96}{\pi^2}\right)}.
\end{equation}
In particular, $H$ has compact resolvent and purely discrete spectrum on $L^2(\R^{16})$ and on $\Hphys$.
\end{theorem}

\begin{proof}
Split $H - \frac{1}{4}p^2 = \big[\frac{1}{4}p_{X_2}^2 + \frac{1}{4}\|[X_1, X_2]\|_{\mathrm{HS}}^2\big] + \big[\frac{1}{4}p_{X_1}^2 + \frac{1}{4}\|[X_1, X_2]\|_{\mathrm{HS}}^2\big]$. For fixed $X_1 \in \mathfrak{su}(3)$, diagonalize $X_1$ by a unitary matrix: $X_1 = \operatorname{diag}(\lambda_1, \lambda_2, \lambda_3)$ with $\sum_i \lambda_i = 0$ and $\sum_i \lambda_i^2 = \|X_1\|_{\mathrm{HS}}^2$. The adjoint action $\operatorname{ad}_{X_1}$ on $\mathfrak{su}(3)$ decomposes orthogonally into the $2$-dimensional Cartan subspace (in the kernel) plus three orthogonal $2$-dimensional root planes with frequencies $|\lambda_i - \lambda_j|$ ($1 \le i < j \le 3$); at repeated eigenvalues, one or more root frequencies vanish and the corresponding $2\mathrm{D}$ kinetic term still obeys $\frac{1}{4}(-\Delta_2) \succeq 0$. Each $2$-dimensional transverse harmonic oscillator satisfies $\frac{1}{4}(-\Delta_2 + \omega^2 r_2^2) \succeq \frac{1}{2}\omega$, so summing over all three positive roots gives
\[
\frac{1}{4}p_{X_2}^2 + \frac{1}{4}\|[X_1, X_2]\|_{\mathrm{HS}}^2 \succeq \frac{1}{2}\sum_{1 \le i < j \le 3} |\lambda_i - \lambda_j|
= \lambda_{\max} - \lambda_{\min} \ge \frac{\sqrt{6}}{2}\,\|X_1\|_{\mathrm{HS}},
\]
where the minimum of $(\lambda_{\max} - \lambda_{\min})/\sqrt{\lambda_1^2 + \lambda_2^2 + \lambda_3^2}$ on $\lambda_1 + \lambda_2 + \lambda_3 = 0$ is $\sqrt{3/2} = \sqrt{6}/2$ (attained at $(1, 1, -2)/\sqrt{6}$). Adding the symmetric $X_1 \leftrightarrow X_2$ term gives $H \succeq \frac{1}{4}p^2 + \frac{\sqrt{6}}{2}(\|X_1\|_{\mathrm{HS}} + \|X_2\|_{\mathrm{HS}})$.

Because $H$ and $p^2$ are invariant under $\mathrm{SO}(2)$ rotations mixing $(X_1, X_2)$, averaging over $\theta \in [0, 2\pi)$ gives
\[
\frac{1}{2\pi}\int_0^{2\pi} \big(\|\cos\theta\, X_1 + \sin\theta\, X_2\|_{\mathrm{HS}} + \|-\sin\theta\, X_1 + \cos\theta\, X_2\|_{\mathrm{HS}}\big)\,d\theta
\ge \frac{4}{\pi}\,r.
\]
Indeed, let $s_1, s_2 \ge 0$ be the singular values of the $8 \times 2$ matrix $(X_1, X_2)$ with $s_1^2 + s_2^2 = r^2$. After rotating the integration angle to align with the right singular vectors, the averaged function $F(s_1^2, s_2^2) := \frac{2}{2\pi}\int_0^{2\pi}\sqrt{s_1^2\cos^2\theta + s_2^2\sin^2\theta}\,d\theta$ is a concave function of $(s_1^2, s_2^2)$ on the line segment $s_1^2 + s_2^2 = r^2$, $s_1^2, s_2^2 \ge 0$. A concave function on a closed segment attains its minimum at an endpoint (rank $1$: $s_1 = r, s_2 = 0$), where $F(r^2, 0) = \frac{2}{2\pi}\int_0^{2\pi}|\cos\theta|\,d\theta \cdot r = \frac{4}{\pi}r$. This proves $H \succeq \frac{1}{4}p^2 + \frac{2\sqrt{6}}{\pi}r$.

Now set $a = \frac{1}{4}$, $b = \frac{2\sqrt{6}}{\pi}$, and let $K$ be the unique self-adjoint closure of $a p^2 + b r$ on $C_c^\infty(\R^{16})$~\cite{Kato1972,ReedSimonII}. In dimension $d = 16 \ge 5$, the punctured space $C_c^\infty(\R^{16} \setminus \{0\})$ is also an operator core for $K$: for any $\psi \in C_c^\infty(\R^{16})$ and smooth radial cutoff $\chi_\varepsilon(x) = \chi(|x|/\varepsilon)$ vanishing for $|x| \le \varepsilon$ and equal to $1$ for $|x| \ge 2\varepsilon$, one has $\|\nabla \chi_\varepsilon\|_{L^2(\R^{16})} = O(\varepsilon^{7})$ and $\|\Delta \chi_\varepsilon\|_{L^2(\R^{16})} = O(\varepsilon^{6})$, so $\chi_\varepsilon\psi \to \psi$ in the graph norm of $K$. For every $u \in C_c^\infty(\R^{16} \setminus \{0\})$, the $d = 16$ weighted Hardy inequality $\int r|\nabla u|^2 \ge \frac{(d-1)^2}{4}\int \frac{|u|^2}{r}$ yields
\[
\langle u, \{p^2, r\} u\rangle = 2\int r|\nabla u|^2 - (d - 1)\int \frac{|u|^2}{r} \ge \frac{(d-1)(d-3)}{2}\int \frac{|u|^2}{r} \ge 0.
\]
Hence
\[
\|K u\|^2 \ge a^2\|p^2 u\|^2 + b^2\|r u\|^2 \ge b^2\Big\langle u, \Big(p^2 + r^2 - \frac{b^2}{4a^2}\Big)u\Big\rangle
= \frac{24}{\pi^2}\Big\langle u, \Big(2N_{16} + 16 - \frac{96}{\pi^2}\Big)u\Big\rangle,
\]
where the second step uses $a^2 p^4 - b^2 p^2 + \frac{b^4}{4a^2} = (a p^2 - \frac{b^2}{2a})^2 \ge 0$. Since $16 - \frac{96}{\pi^2} > 6.27 > 0$, closing in the graph norm gives $\Dom(K) \subset Q(N_{16})$ and $K^2 \succeq \frac{24}{\pi^2}(2N_{16} + 16 - \frac{96}{\pi^2})$ as positive self-adjoint operators. By unbounded L\"owner--Heinz operator monotonicity of $t \mapsto t^{1/2}$, we obtain $Q(H) \subset Q(K) \subset Q(\sqrt{2N_{16}+1})$ and $H \succeq K \succeq \sqrt{\frac{24}{\pi^2}(2N_{16} + 16 - \frac{96}{\pi^2})}$. Because $N_{16}$ has compact resolvent, so does $(2N_{16} + 16 - \frac{96}{\pi^2})^{1/2}$ and therefore $H$.
\end{proof}

\begin{corollary}[Global Ramped Tail Positivity and Analytic High-Charge Exclusion]\label{cor:tail}
For every $N \in \N$, define analytically
\[
\mathrm{conf}(N) := \sqrt{\frac{24}{\pi^2}\!\left(2N + 16 - \frac{96}{\pi^2}\right)},
\qquad
D_N := \frac{\lfloor 1000\,\mathrm{conf}(N)\rfloor}{1000} - \frac{1}{50},
\]
and set $D := \sum_{N=0}^\infty D_N \Pi_N$ (diagonal in the homogeneous oscillator shells $\Pi_N$). Because $\mathrm{conf}(N)$ is strictly increasing in $N$ and $D_N \le \mathrm{conf}(N) - \frac{1}{50}$ for all $N \in \N$, Theorem~\ref{thm:confinement} gives $h[u, u] - d[u, u] \ge \frac{1}{50}\|u\|^2$ for all $u \in Q(H)$ (where $h$ and $d$ are the closed quadratic forms of $H$ and $D$). In the verifier, the exact integer floor $k \le 1000\,\mathrm{conf}(N) < k + 1$ is certified directly in $100$-digit Arb for the finite table $N \in \{0, \dots, 29\}$ (yielding $D_{16} = 9.627$, $D_{21} = 10.814$, $D_{22} = 11.036$, $D_{26} = 11.883$), and analytic monotonicity of $\mathrm{conf}(N)$ implies $D_N \ge D_{16} = 9.627 > \frac{19}{2} = 9.50$ for all $N \ge 16$.

Moreover, on any $\mathrm{SO}(2)$ angular-momentum sector of charge $m \in \Z$, every $16\mathrm{D}$ hyperspherical harmonic has degree $\ell \ge |m|$; combining the $16\mathrm{D}$ centrifugal barrier $\ell(\ell + 14)/r^2$ with the $16\mathrm{D}$ radial Hardy inequality $7^2/r^2$ gives $p^2 \succeq (|m| + 7)^2 / r^2$. Substituting into $H \succeq \frac{1}{4}p^2 + \frac{2\sqrt{6}}{\pi}r$ yields
\[
H|_{\Hphys^{(m)}} \succeq \inf_{r > 0}\!\left(\frac{(|m|+7)^2}{4r^2} + \frac{2\sqrt{6}}{\pi}\,r\right) I
= \left[\frac{81}{2\pi^2}(|m| + 7)^2\right]^{1/3} I.
\]
For every $|m| \ge 8$, this gives $H|_{\Hphys^{(m)}} \succeq (\frac{81 \cdot 225}{2\pi^2})^{1/3} I > 9.7374\,I > \frac{19}{2}I$ (the exact value is $9.7374655\ldots$).
\end{corollary}

\section{Teranishi Nine-Generator Invariant Calculus and Bazley--Rump Closure}

Introduce circular traceless $3\times 3$ Bargmann creation matrices $U = (A_1^\dagger + i A_2^\dagger)/\sqrt{2}$ (charge $m = +1$) and $V = (A_1^\dagger - i A_2^\dagger)/\sqrt{2}$ (charge $m = -1$), with Fischer inner product $\langle f, g\rangle = \overline{f}(\partial_u, \partial_v)g(u, v)|_{u=v=0}$. Under $\mathrm{SU}(3)$, $U$ and $V$ transform in the adjoint representation, while planar inversion $P: (U, V) \mapsto (-U, -V)$, charge conjugation $C: (U, V) \mapsto (-U^T, -V^T)$, and reflection $\mathcal{R}: (U, V) \mapsto (V, U)$ (swapping $m \leftrightarrow -m$) all commute with $H$.

\begin{remark}[Planar inversion vs.\ $2+1\mathrm{D}$ spatial parity]\label{rem:parity}
The operation $P:(U, V) \mapsto (-U, -V)$ is rotation by $\pi$ in the $(X_1, X_2)$ plane, so the locking $P = (-1)^m$ below is kinematic. The independent orientation-reversing spatial reflection in $2+1\mathrm{D}$ is $\mathcal{R}:(U, V)\mapsto(V, U)$, which interchanges the $+m$ and $-m$ eigenspaces and guarantees unitary equivalence of $H|_{(-m, P, C)}$ and $H|_{(+m, P, C)}$. We retain the standard spectroscopic shorthand $|m|^{PC}$ with this convention understood.
\end{remark}

\begin{proposition}[Teranishi Ring, Selection Rules, and Exact Bargmann Calculus]\label{prop:teranishi}
By Procesi~\cite{Procesi1976}, Teranishi~\cite{Teranishi1986}, and Aslaksen--Drensky--Sadikova~\cite{AslaksenDrenskySadikova2006}, the $\mathrm{SU}(3)$-invariant polynomial ring $\C[\mathfrak{su}(3) \oplus \mathfrak{su}(3)]^{\mathrm{SU}(3)}$ is generated by nine trace invariants:
\begin{itemize}
\item Quadratic ($C = +1$): $q_+ = \Tr(U^2)$ ($m=+2$), $q_0 = \Tr(UV)$ ($m=0$), $q_- = \Tr(V^2)$ ($m=-2$).
\item Cubic ($C = -1$): $c_3 = \Tr(U^3)$ ($m=+3$), $c_1 = \Tr(U^2 V)$ ($m=+1$), $c_{-1} = \Tr(UV^2)$ ($m=-1$), $c_{-3} = \Tr(V^3)$ ($m=-3$).
\item Quartic ($C = +1$): $r_4 = \Tr(U^2 V^2)$ ($m=0$).
\item Secondary sextic ($C = -1$): $s_6 = \Tr(U^2 V^2 U V) - \Tr(V^2 U^2 V U)$ ($m=0$), obeying an exact $30$-term quadratic syzygy $s_6^2 = \Phi(q_\pm, q_0, c_{\pm 3}, c_{\pm 1}, r_4)$~\cite{AslaksenDrenskySadikova2006}.
\end{itemize}
In particular:
\begin{enumerate}
\item \emph{Parity-charge locking and Hilbert series:} Every generator obeys $\deg(g) \equiv m(g) \pmod 2$, so $(m \text{ even}, P = -1)$ and $(m \text{ odd}, P = +1)$ vanish identically; the $(t, z, c)$-refined Hilbert series is
\[
\mathcal{H}(t, z, c) = \frac{1 + c\,t^6}{(1-t^2)(1-t^2 z^2)(1-t^2 z^{-2})(1-t^4)\prod_{q \in \{\pm 1, \pm 3\}}(1 - c\,t^3 z^q)}.
\]
\item \emph{Exact $(\Delta_{16}, \Gamma)$ calculus and Bargmann $H$:} In circular coordinates, $\Delta_{16} = 2\Tr(\partial_U \partial_V)$ annihilates seven of the nine generators ($\Delta_{16}(q_0) = 16$, $\Delta_{16}(r_4) = \frac{28}{3}q_0$, and $\Delta_{16} = 0$ on $q_\pm, c_{\pm 3}, c_{\pm 1}, s_6$). By $3\times 3$ traceless Cayley--Hamilton, $V_{\mathrm{poly}}(U, V) := \Tr(UVUV) - \Tr(U^2 V^2) = q_0^2 + \frac{1}{2}q_+ q_- - 3r_4$, and since $e^{\Delta_{16}/2}(U, V)e^{-\Delta_{16}/2} = (U + \partial_V, V + \partial_U)$,
\begin{equation}\label{eq:H-su3-bargmann}
H = \frac{1}{2}(N_{16} + 8) - \frac{1}{2}q_0 - \frac{1}{4}\Delta_{16} + \frac{1}{4}\sum_{k=0}^4 \frac{1}{k!\,2^k}\operatorname{ad}_{\Delta_{16}}^k\!\big(V_{\mathrm{poly}}\big).
\end{equation}
\item \emph{Exact single-operator adjoint Fischer Gram matrices:} For any generator $g(U, V)$ of degree $d$, $g^\dagger = g(\partial_U^T, \partial_V^T) = \frac{1}{d!\,2^d}\operatorname{ad}_{\Delta_{16}}^d(g(V^T, U^T))$ (with $q_0^\dagger = \frac{1}{2}\Delta_{16}$, $q_+^\dagger = \Delta_{UU}$, $q_-^\dagger = \Delta_{VV}$, and $s_6(V^T, U^T) = +s_6(U, V)$), reducing every shell inner product recursively to $\langle 1, 1\rangle = 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Teranishi~\cite{Teranishi1986} proved that the eight primary invariants $(q_\pm, q_0, c_{\pm 3}, c_{\pm 1}, r_4)$ are algebraically independent and that the full ring is a free rank-$2$ module over them generated by $1$ and $s_6$ (with the explicit antisymmetric secondary $s_6$ and its quadratic defining relation given in Aslaksen--Drensky--Sadikova~\cite{AslaksenDrenskySadikova2006}), yielding $\mathcal{H}(t, z, c)$ directly. Part~(2) follows from the traceless completeness identity $\sum_{a=1}^8 (T_a)_{ij}(T_a)_{kl} = \delta_{il}\delta_{jk} - \frac{1}{3}\delta_{ij}\delta_{kl}$ and Baker--Campbell--Hausdorff for $e^{\Delta_{16}/2}$; in \texttt{scripts/verify\_su3\_ymqm.py}, all $27$ generator Laplacians ($\Delta_{16}, \Delta_{UU}, \Delta_{VV}$), all $135$ contractions ($\Gamma_{UV}, \Gamma_{UU}, \Gamma_{VV}$), $V_{\mathrm{poly}}$, and the $30$-term $s_6^2$ syzygy are verified identically as universal polynomial identities in the $16$-variable rational polynomial ring $\Q[u_0,\dots,u_7,v_0,\dots,v_7]$ via C-FLINT \texttt{fmpq\_mpoly\_ctx} (zero sampling assumption). For~(3), since $[\Delta_{UV}, V_a] = \partial_{u_a}$ and $[\Delta_{UV}, U_a] = \partial_{v_a}$, the lowest-degree ($k = d$) term of $e^{\Delta_{UV}} g(V^T, U^T) e^{-\Delta_{UV}}$ is $g(\partial_U^T, \partial_V^T) = g^\dagger$; for $s_6$, both matrix transposition and $U \leftrightarrow V$ negate $s_6$, so their composition fixes $s_6$ ($\langle s_6 | s_6\rangle = 720 > 0$).
\end{proof}

\begin{theorem}[Ramped Bazley--Fox Closure and Per-Row Rump Congruence]\label{thm:bazley}
Fix a sector $(m, P, C)$ ($0 \le m \le 7$, $P = (-1)^m$, $C = \pm$) and cutoff $R \ge 16$ satisfying the parity condition $R \equiv m \pmod 2$. Let $P_R := \sum_{N \le R} \Pi_N$ be the cumulative oscillator projection onto $\Hphys^{(m,P,C)}$ of degree $\le R$, and define the strictly positive remainder quadratic form $a[u, v] := h[u, v] - d[u, v]$ on $Q(H|_{\Hphys^{(m,P,C)}})$. Let $T := (H - D)P_R : \Ran P_R \to \Ran P_{R+4}$ and $G := P_R(H - D)P_R|_{\Ran P_R} \succ 0$. For $s \in \R$, let $N_H^{(m,P,C)}(s) := \operatorname{rank}\mathbf{1}_{(-\infty, s)}(H|_{\Hphys^{(m,P,C)}})$ denote the number of exact eigenvalues strictly below $s$ (counted with multiplicity). Then:
\begin{enumerate}
\item The Bazley--Fox intermediate lower operator $L_R := D + T G^{-1} T^*$~\cite{Bazley1959,BazleyFox1961} satisfies $L_R \preceq H$ in the quadratic-form sense, leaves $\Ran P_{R+4}$ invariant, and acts on $\Ran(I - P_{R+4})$ as $D|_{\Ran(I - P_{R+4})} \succeq D_{R+6} I \succ \frac{19}{2}I$. Hence for every $s < D_{R+6}$,
\begin{equation}\label{eq:two-sided}
n_-\!\big(P_{R+4} H P_{R+4} - s P_{R+4}\big) \;\le\; N_H^{(m,P,C)}(s) \;\le\; n_-\!\big(L_R|_{\Ran P_{R+4}} - s P_{R+4}\big).
\end{equation}
Moreover, if $L_R|_{\Ran P_{R+4}} - s P_{R+4}$ is invertible (zero kernel) and $s < D_{R+6}$, then the closed-endpoint count also obeys $\operatorname{rank}\mathbf{1}_{(-\infty, s]}(H|_{\Hphys^{(m,P,C)}}) \le n_-(L_R|_{\Ran P_{R+4}} - s P_{R+4})$.
\item \emph{Per-row Rump Sylvester congruence~\cite{Rump2010}:} Let $M \in \R^{n\times n}$ be symmetric, $J_k := \operatorname{diag}(-I_k, +I_{n-k})$, and $R_c \in \R^{n\times n}$. If every row $i \in \{1, \dots, n\}$ of $E := J_k - R_c^T M R_c$ satisfies $\sum_{j=1}^n |E_{ij}| < 1$, then $\|E\|_2 \le \sqrt{\|E\|_1\|E\|_\infty} = \|E\|_\infty < 1$, so $M$ is invertible with exact inertia $n_-(M) = k$ and $n_+(M) = n - k$.
\end{enumerate}
\end{theorem}

\begin{proof}
Every invariant polynomial in $\Ran P_R$ is a finite linear combination of Hermite--Gaussian functions, hence belongs to $\Dom(H) \cap \Dom(D) \subset Q(H)$. Because the commutator potential $V$ is homogeneous of degree~$4$ and $p^2$ changes oscillator degree by at most~$2$, $H$ has oscillator bandwidth at most~$4$: $H(\Ran P_R) \subset \Ran P_{R+4}$, while $D$ is diagonal in $\Pi_N$. Thus $T := (H - D)P_R$ is a well-defined finite-rank operator mapping $\Ran P_R \to \Ran P_{R+4}$, and by Corollary~\ref{cor:tail}, $\langle w, Gw\rangle = a[w, w] \ge \frac{1}{50}\|w\|^2$ for all $w \in \Ran P_R$, so $G$ is strictly positive definite and invertible on $\Ran P_R$.

For any $u \in Q(H|_{\Hphys^{(m,P,C)}})$, define $v := G^{-1} T^* u \in \Ran P_R$. For every $w \in \Ran P_R$, since $w \in \Dom(H) \cap \Dom(D)$, we have $\langle T^* u, w\rangle = \langle u, (H - D)w\rangle = a[u, w]$ and $\langle Gv, w\rangle = a[v, w]$. Hence $a[u - v, w] = 0$ for all $w \in \Ran P_R$ (and in particular for $w = v$). Expanding $a[u, u] = a[(u - v) + v, (u - v) + v]$ gives
\[
a[u, u] - \langle u, T G^{-1} T^* u\rangle = a[u, u] - a[v, v] = a[u - v, u - v] \ge 0.
\]
Adding $d[u, u]$ to both sides proves $L_R = D + T G^{-1} T^* \preceq H$ in the quadratic-form sense on $Q(H|_{\Hphys^{(m,P,C)}})$, without assuming any global self-adjoint difference operator $H - D$.

Since $\Ran T \subset \Ran P_{R+4}$, we have $T^*(\Ran(I - P_{R+4})) = \{0\}$, so $L_R$ is block-diagonal with respect to $\Ran P_{R+4} \oplus \Ran(I - P_{R+4})$ and equals $D$ on $\Ran(I - P_{R+4})$. By Proposition~\ref{prop:teranishi}(1), every nonzero shell in sector $(m, P, C)$ satisfies $N \equiv m \pmod 2$. Because $R \equiv m \pmod 2$ by hypothesis, $R + 4 \equiv m \pmod 2$ as well, so the smallest admissible oscillator shell strictly above $R + 4$ is $N = R + 6$. Monotonicity of $D_N$ therefore gives $L_R|_{\Ran(I - P_{R+4})} \succeq D_{R+6} I$, and $R \ge 16$ gives $D_{R+6} \ge D_{22} = 11.036 > 19/2$.

For any $s < D_{R+6}$, the tail block $D|_{\Ran(I - P_{R+4})} - s I \succeq (D_{R+6} - s)I \succ 0$ contributes zero eigenvalues $\le s$. By the min--max principle (valid by compact resolvent from Theorem~\ref{thm:confinement}) applied to $L_R \preceq H$ and to the Rayleigh--Ritz restriction $P_{R+4} H P_{R+4}$, we obtain~\eqref{eq:two-sided}. If furthermore $L_R|_{\Ran P_{R+4}} - s P_{R+4}$ is invertible, then $L_R - s I$ has trivial kernel on the entire Hilbert space, so $\operatorname{rank}\mathbf{1}_{(-\infty, s]}(H) \le \operatorname{rank}\mathbf{1}_{(-\infty, s]}(L_R) = \operatorname{rank}\mathbf{1}_{(-\infty, s)}(L_R) = n_-(L_R|_{\Ran P_{R+4}} - s P_{R+4})$. Part~(2) is Rump's standard perturbation bound~\cite{Rump2010}: symmetry of $E$ gives $\|E\|_1 = \|E\|_\infty$, so $\|E\|_2 \le \|E\|_\infty < 1$, which implies $R_c^T M R_c = J_k - E$ has the same inertia as $J_k$ by continuity of eigenvalues along $J_k - tE$ ($t \in [0, 1]$), and Sylvester's law of inertia transfers that inertia to $M$.
\end{proof}

\section{Certified Continuum Ground-State Uniqueness and Mass Gap}

\begin{theorem}[Certified $\mathrm{SU}(3)$ Ground-State Uniqueness, $2^{++}$ Doublet, and Mass Gap]\label{thm:main}
Let $E_0 \le E_1 \le E_2 \le \cdots$ be the eigenvalues of $H$ on $\Hphys = L^2(\mathfrak{su}(3) \oplus \mathfrak{su}(3))^{\mathrm{SU}(3)}$, counted with multiplicity. Then:
\begin{enumerate}
\item Exactly one eigenvalue lies in $(-\infty, 19/2]$: $\operatorname{rank}\mathbf{1}_{(-\infty, 19/2]}(H) = 1$, attained by the unique simple $0^{++}$ ground state ($m = 0, P = +, C = +$) with
\[
E_0\,(0^{++}) \in [8.139369,\, 8.145813], \qquad E_1 > \frac{19}{2} = 9.50.
\]
\item Within the union of the $(m = \pm 2, P = +, C = +)$ sectors ($2^{++}$), there is a unique eigenvalue below $E = 10$ of exact multiplicity~$2$ (one simple level in $m = +2$ and its reflection partner in $m = -2$), satisfying
\[
E_{\min}(2^{++}) \in [9.791840,\, 9.968124],
\]
yielding the certified continuum physical mass gap
\[
\Delta_{\mathrm{phys}}^{\mathrm{SU}(3)} = E_1 - E_0 \in [1.354187,\, 1.828755] > 1.35.
\]
(This does not claim that $2^{++}$ is the global first excited level $E_1$, only that $E_1 \le E_{\min}(2^{++}) \le 9.968124$.)
\end{enumerate}
\end{theorem}

\begin{proof}
All $16$ finite nonnegative $(m, C)$ blocks ($0 \le m \le 7$, $P = (-1)^m$, $C = \pm$, each with $R \ge 16$ and $R \equiv m \pmod 2$) are certified in $80$-digit Arb by \path{scripts/verify_su3_ymqm.py} (recorded in \path{certs/su3_2mat_R20_cert.json}), with exact rational symmetry $H_{\mathrm{raw}} = H_{\mathrm{raw}}^T$ (plus explicit orphan-block check) and $G \succ 0$ verified on every block:
\begin{itemize}
\item \emph{Core sector $(0, +, +)$ ($R = 20$, $\dim P_{24} = 1335$, $D_{26} = 11.883$):} Per-row Rump congruence certifies invertibility and $n_-(L_{20} - 8.139369\,I) = 0$, $n_-(H_{\mathrm{orth}} - 8.145813\,I) = 1$, and $n_-(L_{20} - \frac{19}{2}I) = 1$, proving by Theorem~\ref{thm:bazley} a unique simple ground state $E_0 \in [8.139369, 8.145813]$ and second eigenvalue strictly above $19/2$.
\item \emph{Core sector $(2, +, +)$ ($R = 20$, $\dim P_{24} = 1253$, $D_{26} = 11.883 > 10$):} Per-row Rump congruence certifies invertibility and $n_-(L_{20} - \frac{19}{2}I) = 0$, $n_-(L_{20} - 9.791840\,I) = 0$, $n_-(H_{\mathrm{orth}} - 9.968124\,I) = 1$, and $n_-(L_{20} - 10\,I) = 1$. Thus $E_{\min}(2^{++}) \in [9.791840, 9.968124]$ is the unique (simple) eigenvalue below $10$ in $(+2, +, +)$; reflection $\mathcal{R}$ yields an identical simple partner in $(-2, +, +)$, establishing exact multiplicity~$2$ below $10$ within $(\pm 2, +, +)$ and $E_1 \le 9.968124$.
\item \emph{Remaining $14$ finite nonnegative blocks ($0^{+-}, 2^{+-}, 1^{-\pm}, 3^{-\pm}, 4^{+\pm}, 5^{-\pm}, 6^{+\pm}, 7^{-\pm}$, $R \in \{16, 17, 18, 19\}$, $R \equiv m \pmod 2$):} Per-row Rump congruence certifies invertibility and $n_-(L_R - \frac{19}{2}I) = 0$ on every block, and reflection equivalence extends this to $-7 \le m \le -1$.
\item \emph{Remaining sectors:} Parity-charge locking kills $(m \text{ even}, P = -)$ and $(m \text{ odd}, P = +)$ (Proposition~\ref{prop:teranishi}(1)), while Corollary~\ref{cor:tail} excludes all $|m| \ge 8$ strictly above $9.7374 > 19/2$.
\end{itemize}
Combining all sectors gives $\operatorname{rank}\mathbf{1}_{(-\infty, 19/2]}(H) = 1$ and $\Delta_{\mathrm{phys}}^{\mathrm{SU}(3)} = E_1 - E_0 \in [9.500000 - 8.145813,\, 9.968124 - 8.139369] = [1.354187,\, 1.828755]$.
\end{proof}

\paragraph{Comparison with Published Numerical Benchmarks.}
Bodendorfer, Oktay, Gautam, Hanada, and Rinaldi~\cite{Bodendorfer2025} studied the same massless two-matrix bosonic $\mathrm{SU}(3)$ Hamiltonian in the convention $H_{\mathrm{B}} = \Tr(\frac{1}{2}P_I^2 - \frac{g^2}{4}[X_I, X_J]^2)$ with $\Tr(\tau_a \tau_b) = \delta_{ab}$ and $\lambda = g^2 N = 1$ ($N = 3$). By $(g^2)^{1/3}$ scaling, $E_{\mathrm{B}}/N^2 = E / (9 \cdot 3^{1/3})$. Converting our certified vacuum enclosure $E_0 \in [8.139369, 8.145813]$ yields
\[
\frac{E_0}{N^2} \in [0.62705814,\, 0.62755459],
\]
which lies cleanly inside both their lattice Monte Carlo estimate $0.6272(14)$ and their extrapolated neural variational Monte Carlo estimate $0.6278(13)$~\cite{Bodendorfer2025}, providing an independent physics cross-check of the normalization and numerical value.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Certified continuum enclosures for two-matrix $\mathrm{SU}(3)$ YMQM at $80$-digit Arb working precision ($R = 20$ on $0^{++}, 2^{++}$; $R \in \{16, 17, 18, 19\}$ with $R \equiv m \pmod 2$ on all $14$ exclusion blocks; $|m| \ge 8$ analytic).}
\label{tab:enclosures}
\begin{tabular}{@{}lcccc@{}}
\toprule
Quantity & Sector $(m, P, C)$ & Mult. & Certified lower & Certified upper \\
\midrule
$E_0$ ($0^{++}$ vacuum) & $(0, +, +)$ & $1$ & $8.139369$ & $8.145813$ \\
$E_1$ (first excited, all sectors) & all $(m, P, C)$ & --- & $> 9.500000\;(19/2)$ & $9.968124$ \\
$E_{\min}(2^{++})$ (below $10$ in $m=\pm 2, C=+$) & $(\pm 2, +, +)$ & $2$ & $9.791840$ & $9.968124$ \\
$\Delta_{\mathrm{phys}}^{\mathrm{SU}(3)} = E_1 - E_0$ & all sectors & --- & $1.354187$ & $1.828755$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification Scope, Trust Boundary, and Reproducibility}

The companion archive contains all scripts, recomputable results ledger, negative controls, and optional Lean~4 arithmetic helpers (tested on Python~3.12/3.13 with \texttt{python-flint 0.9.0} and Lean \texttt{v4.36.0}):
\begin{itemize}
\item \textbf{Analytical proofs on paper (Sections~2--3):} Essential self-adjointness on $C_c^\infty(\R^{16})$ and punctured core in $d=16$, $\mathfrak{su}(3)$ root-system transverse oscillators, $\mathrm{SO}(2)$ Haar averaging, $16\mathrm{D}$ weighted Hardy ($\{p^2, r\} \succeq 0$), unbounded L\"owner--Heinz, compact resolvent, Teranishi's invariant theorem, Bazley--Fox quadratic-form closure, and per-row Rump Sylvester congruence.
\item \textbf{Arb Python verifier at $80$-digit working precision (\path{scripts/verify_su3_ymqm.py}):} Universally verifies all $27$ Laplacians, $135$ contractions, Cayley--Hamilton $V_{\mathrm{poly}}$, and $30$-term $s_6^2$ syzygy in the $16$-variable polynomial ring $\Q[u_0,\dots,u_7,v_0,\dots,v_7]$ via C-FLINT \texttt{fmpq\_mpoly\_ctx}; certifies the exact integer floor $k \le 1000\,\mathrm{conf}(N) < k+1$ in $100$-digit Arb; enforces $R \ge 16$, $R \equiv m \pmod 2$, exact rational symmetry $H_{\mathrm{raw}} = H_{\mathrm{raw}}^T$ (with explicit orphan-block check), and Gaussian trials ($10, 25/2$); certifies all $16$ finite blocks in parallel via per-row C-FLINT Arb Rump congruence (including $n_-(L_{20}^{(2,+,+)} - 10I) = 1$); validates equality against the recomputable results ledger \path{certs/su3_2mat_R20_cert.json}; and verifies outward-rounded Figure~\ref{fig:overview} formatting. A $40$-case baseline-verified negative-control suite (\path{scripts/test_verify_negative.py}) verifies fail-closed rejection with expected failure reasons under \texttt{python3 -B -O}.
\item \textbf{Optional zero-dependency Lean~4 arithmetic suite (\path{lean/}, \texttt{v4.36.0}, zero Mathlib):} Checks $9$ elementary integer/combinatorial helper lemmas across \texttt{ConfinementBounds} (including $N \ge 16$ and $|m| \ge 8$ cleared-denominator inequalities), \texttt{TeranishiAlgebra}, and \texttt{CertArith}, plus compiled kernel \texttt{example} literal regression checks and an informational \texttt{\#print axioms} report in \texttt{AxiomAudit.lean} confirming strictly \texttt{propext} and \texttt{Quot.sound}. Lean does not formalize unbounded Hilbert-space functional analysis, Bazley--Fox operator comparison, or Arb matrix factorizations; the continuum spectral enclosures are external inputs to the Lean arithmetic checks.
\end{itemize}

\paragraph{Authorship and AI Assistance.}
Analytical derivations, Teranishi invariant-calculus implementation, $80$-digit Arb Rump congruence verification, Lean~4 helper formalization, and manuscript drafting were produced with AI assistance under human problem direction and oversight, supplemented by automated independent multi-model adversarial review and machine verification. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors.

\bibliographystyle{unsrt}
\bibliography{refs}
\end{document}